\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[hmargin=1in,vmargin=0.9in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\usepackage{hyperref}
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Free-invisible tidal histories and cubic identification on vacuum plane waves},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{Free-invisible tidal histories and cubic identification on vacuum plane waves}
\author{Lin Tao\\[2pt]\small Independent Researcher, Shanghai, China\\
    \small\href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\enspace
    \href{https://orcid.org/0009-0004-1291-515X}{ORCID: 0009-0004-1291-515X}}
\hypersetup{pdfauthor={Lin Tao}}
\date{December 19, 2026}

\allowdisplaybreaks[2]
\begin{document}
\maketitle
\begin{abstract}
We study what complex tree-level scalar cubic measurements reveal about
vacuum sandwich plane waves beyond their free endpoint transfer. We
construct arbitrarily weak, distinct linearly polarized tidal histories
with identical symplectic and metaplectic endpoint data. A common
switched cubic interaction separates them using normalized wave
packets chosen for the pair. On the kernel of the flat free-transfer
derivative, allowing both tidal polarizations, the spatially homogeneous
experiment is injective precisely when the incoming momentum band
intersects the sum of the outgoing bands. A fixed compact spatial
aperture gives injectivity on any three nonempty open bands. For
bounded affine frequencies, exact free moments and a compactly
supported tidal perturbation in an $H^s$ ball of radius $M$, the
deterministic $L^2$ reconstruction error has order
$M[\log\log(M/\varepsilon)/\log(M/\varepsilon)]^s$ as the supremum
complex packet noise $\varepsilon$ tends to zero relative to $M$.
For a specified annular geometry reaching arbitrarily large affine
frequencies, we obtain an algebraic upper bound.
\end{abstract}
\noindent\textbf{Keywords.} Vacuum plane waves, cubic scattering, Jacobi transfer, scalar wave packets, inverse stability.

\section{Conventions and weak region}\label{conventions-and-weak-region}

Use units with sandwich interval {[}0,1{]}, transverse axes fixed, and
\[
 ds^2=-2\,du\,dv+dx^Tdx+x^TH(u)x\,du^2,\qquad
 H=\operatorname{diag}(h,-h),\quad \|h\|_\infty<1/100.
\] The only possible Ricci component is \(-\operatorname{tr}H=0\). Use a
real massless scalar and interaction action
\(-g\int du\,dv\,d^2x\,\chi(u)\phi^3/3!\) with fixed real nonzero \(g\).
Set \(\rho(t)=e^{-1/t}\) for \(t>0\), zero otherwise,
\(s(t)=\rho(t)/[\rho(t)+\rho(1-t)]\), and \(\chi=s(u+1)s(2-u)\). It
equals one throughout the sandwich. The volume density is one.

On the entire comparison slab \([-1,2]\) no nonzero Jacobi solution
\(X''=HX\) vanishes at two distinct times. Integration by parts between
zeros gives \(\int |X'|^2\le .01(3/\pi)^2\int |X'|^2\). For
\(E''=HE,\ E(0)=I,\ E'(0)=0\), Volterra iteration gives
\(\|E-I\|\le\cosh(.2)-1<.021\) on this slab. Write
\(E=\operatorname{diag}(a,b)\), both positive. No claim of eternal
defocusing or a global Cauchy theorem is needed. Throughout, free
scattering refers to finite-norm one-particle states with positive
conserved null momentum; the \(p_v=0\) co-propagating sector is not
inferred from null data. Free motion beyond the slab is composed as a
unitary even if a particular ray chart later fails.

Write \(F(1,0)\) for transfer of \((X,X')\), with blocks \(E,B,E',B'\)
at 1, where \(B(0)=0,B'(0)=I\). In flat intercept and slope coordinates
the matrix is \(D(-1)F(1,0)\), with \(D(t)\) the upper shear with
off-diagonal block \(tI\). This removes the same free drift for both
waves.

\section{Exact endpoint fiber}\label{exact-endpoint-fiber}

Take \(h_0=\kappa(1+u)\rho(u)\rho(1-u)\) with arbitrarily small fixed
\(\kappa>0\), and vary it only inside \(J=(1/4,3/4)\). For sign
\(\sigma=\pm1\), denote the scalar fundamental matrix by
\(Y_\sigma=\left(\begin{smallmatrix}c&d\\c'&d'\end{smallmatrix}\right)\),
initialized at identity, for \(y''=\sigma h_0 y\). Its determinant is
one. After reordering coordinates the endpoint target is
\(SL(2,\mathbb R)^2\). Differentiating the ODE gives \[
 Y_\sigma(1)^{-1}\delta Y_\sigma(1)
 =\sigma\int_J f(u)
 \begin{pmatrix}-cd&-d^2\\c^2&cd\end{pmatrix}du,\qquad f=\delta h .
\] The six weights are independent on J. Within a sign, \(d/c\) has
derivative \(1/c^2\), proving independence of the three products. Each
product satisfies \(z'''=4\sigma h_0 z'+2\sigma h_0' z\) by
differentiation. A common element of the two spans therefore has
\(z'''=0\) and \((h_0 z^2)'=0\). The polynomial \(z\) of degree at most
two extends to the whole interval. Analyticity of the base inside (0,1)
extends the constant identity there, and the limit at zero forces the
constant to vanish. Thus the intersection is trivial.

For an explicit implicit construction let \(w_i\) be these six unsigned
products, \(\eta=\rho(u-1/4)\rho(3/4-u)\), and \(f_i=\eta w_i\). The
derivative in these directions is invertible by positivity of the
weighted Gram matrix, up to row signs and ordering. Let
\(f_7=\rho(u-1/3)\rho(1/2-u)\), independent of them by analyticity after
division by \(\eta\) on J. Set \[
 h_t=h_0+t f_7+\sum_{i=1}^6 r_i(t)f_i .
\] The ordinary implicit function theorem in local group coordinates
gives unique small smooth corrections through zero fixing both endpoints
exactly for all sufficiently small \(t\). For example use entries 11,
12, 21 in each block since entry 11 stays positive. Choose any
sufficiently small nonzero \(t\). Compactness of the perturbation
support preserves positivity inside (0,1) and the weak bound. The two
profiles differ, with identical closed support. Translation is excluded
by support, reversal about the midpoint by the unchanged unequal edge
shapes, and constant orthogonal conjugation by the fixed positive
principal axis at the edges. These tests also exclude combinations of
the operations.

\section{Free phases and
normalization}\label{free-phases-and-normalization}

Let \(p>0\) denote the positive frequency label multiplying \(-iv\)
(signed covector component \(-p\)). For a factor \(e^{-ipv}\), the
Klein--Gordon equation becomes \[
 i\partial_u\psi=\left[-\Delta_x/(2p)-p x^THx/2\right]\psi .
\] Canonical momentum is \(pX'\). Put \(G=E^{-1}E^{-T}\),
\(Q(u)=\int_0^u G(r)\,dr\), \(W=(\det E)^{-1/2}\). The mode initialized
with transverse momentum \(k\) is \[
 U_{p,k}=W\exp i\left[-pv+\tfrac p2 x^TE'E^{-1}x+
 k^TE^{-1}x-\tfrac1{2p}k^TQk\right].
\] Indeed \(S=E'E^{-1}\) obeys \(S'+S^2=H\), the linear coefficient
obeys \((E^{-T}k)'=-S E^{-T}k\), and \(W'/W=-\operatorname{tr}S/2\).
These identities check the phase and transport separately. Reduction of
order gives \(B=EQ\) by differentiation with the stated initial values.
Thus at exit even Q is fixed by the endpoint. The positive root
continuous from 1 fixes the lift with no hidden sign. Equivalently these
modes give the full unitary on Fourier superpositions and are identical
at exit for every p.~Negative frequencies follow by conjugation. A
common free mass would add only the factor \(\exp[-im^2u/(2p)]\) to free
evolution. The vertex proof uses zero mass.

The flux
\(i\int dv\,d^2x\,\overline U\overleftrightarrow{\partial_v}U'\) gives
\(2p(2\pi)^3\delta(p-p')\delta^2(k-k')\) at zero. Use \[
 d\mu=\frac{dp\,d^2k}{(2\pi)^3\,2p},\qquad U[f]=\int d\mu\,fU,\qquad\|f\|^2=\int d\mu\,|f|^2 .
\] This also follows by integrating the flat mass shell delta over the
conjugate u frequency. Sharp p is a fiber label only.

\section{A physical one-to-two
amplitude}\label{a-physical-one-to-two-amplitude}

Choose daughter \textbf{out} states whose flat future data are the
images of packets \(f_1,f_2\) under the common free scattering operator.
They are identical choices in the two experiments. Backward propagation
then gives precisely \(U[f_j]\) inside each geometry, by uniqueness at
fixed p.~This change of basis enables the same incoming chart for all
three legs while keeping conjugated daughters. Take disjoint daughter p
supports, so their creation-operator product is normalized for unit
packets. The one-vertex contraction cancels \(3!\).

With parent index 0 the amplitude integrates \(f_0\bar f_1\bar f_2\)
against \(\prod_{j=0}^2d\mu_j\) times \[
 -ig(2\pi)^3\delta(p_0-p_1-p_2)\delta^2(k_0-k_1-k_2)
 \int_{-1}^{2}\chi W\,e^{i\,q^TQq}\,du,
\qquad
 q=\sqrt{\frac{p_1p_2}{2p_0}}\left(\frac{k_1}{p_1}-\frac{k_2}{p_2}\right).
\] The v delta cancels the chirps. Substituting \(x=Ey\) gives the
transverse delta and \(W^3\det E=W\). Completing the square in the three
constant phases gives q as displayed. The transverse delta refers to the
transported labels. These distributional steps can equally be taken on
smooth compact momentum packets away from zero, which give rapid spatial
decay on the compact slab.

Both exterior contributions cancel in the difference because the
incoming data and the full exit data agree. Hence only \[
 K_h(q)=\int_0^1 W(u)e^{i q^TQ(u)q}\,du
\] needs comparison. There is no time resolution parameter.

\section{Why equality would force the same tidal
history}\label{why-equality-would-force-the-same-tidal-history}

Assume equal K on the two axes \(q=\sqrt{\lambda}\,e_i\) for
\(1<\lambda<2\) in the fixed units. For each i this gives equal Fourier
transforms of the positive compact measures \[
 \nu_i=(Q_{ii})_*(W\,du|_{[0,1]}).
\] The transforms are entire in \(\lambda\), hence identical everywhere.
Uniqueness follows for example by taking all moments at zero and using
polynomial density on the common enclosing interval.

The two marginal measures suffice because both phase coordinates are
strictly increasing in the same clock. Let \(z(u)=\int_0^u W\,dr\) and
let \(T_i\) be the inverse cumulative function of \(\nu_i\) on its
support. Their common total mass is \(z(1)\). For \(0<z<z(1)\), \[
 T_i(z)=Q_{ii}(u(z)),\qquad
 T_1'=\frac{a^{-2}}{W},\qquad T_2'=\frac{b^{-2}}{W}.
\] The determinant factor in four dimensions fixes the missing clock
exactly, \[
 T_1'T_2'=(ab)^{-2}/W^2=W^2,\qquad
 u(z)=\int_0^z\frac{dr}{\sqrt{T_1'(r)T_2'(r)}} .
\] Thus the two measures determine \(a=(WT_1')^{-1/2}\) and
\(b=(WT_2')^{-1/2}\) in the original u coordinate and hence \(h=a''/a\).
This contradicts Section 2. In particular at least one axis and one
rational \(\lambda\) in the stated open interval give a nonzero
difference by continuity. The continuum argument proves existence of a
single reading. It gives no stability estimate for analytic
continuation.

\section{From a kernel difference to one normalized packet
triple}\label{from-a-kernel-difference-to-one-normalized-packet-triple}

Fix \((p_0,p_1,p_2)=(3,1,2)\) before choosing the separating q. Set
\(k_0=0,\ k_1=\sqrt{2p_1p_2/p_0}\,q,\ k_2=-k_1\). These centers satisfy
both deltas and realize q exactly. Write \(d\ne0\) for the complex K
difference there. Choose positive-radius balls around the centers, small
enough to keep p positive, daughter p intervals disjoint, and the
difference within \(|d|/2\) of d on the conservation surface. Use real
nonnegative envelopes proportional to \(\rho(1-|P-P_j|^2/r^2)\),
\(P=(p,k)\), normalized in \(d\mu\). After removing the common vertex
phase and rotating by \(-\arg d\), the real part gives \[
 |\Delta\mathcal A|\ \ge\
 |g|(2\pi)^3\,\frac{|d|}{2}
 \int\prod_j(d\mu_j f_j)\,
 \delta(p_0-p_1-p_2)\delta^2(k_0-k_1-k_2)>0 .
\] Eliminating the parent leaves a positive integrand on an open
daughter neighborhood with finite positive shell factors. The future
packets remain normalized and orthogonal since free evolution is unitary
and preserves p.~If compact momentum support is also desired in the
future frame, smooth transverse cutoffs there converge in Schwartz
topology on the fixed p bands. The free maps and the displayed packet
functional are continuous in this topology by the chirp, linear change
of variables and Fourier multiplier formula above. Strict separation
persists after sufficiently large finite cutoffs and renormalization.

\section{The flat differential with two tidal
polarizations}\label{the-flat-differential-with-two-tidal-polarizations}

This part is logically separate from the exact nonlinear diagonal
construction. It allows an arbitrary trace-free real symmetric tidal
variation at flat space and concerns the derivative of the switched
vertex on the exact kernel of the transfer derivative, not a
differential along a general curved background. For this calculation use
the convention \(e^{ip v+i k\cdot x}\) for the flat mode's spatial
phase; conjugation with the corresponding \(k\mapsto-k\) relabeling
converts the previous convention. This affects neither an equal-data
conclusion nor any bandwidth condition expressed in the consistently
relabeled momenta.

\subsection{Statement and observation
bands}\label{statement-and-observation-bands}

Let the allowed tidal support \(K\) be compact with nonempty interior.
Let \(U_0,U_1,U_2\) be bounded open subsets of
\((0,\infty)\times\mathbb R^2\) for the incoming and two outgoing legs.
Use a nonzero coupling \(\lambda\) and a fixed real smooth compact
switch \(\chi(u)>0\) near \(K\). For the massless real scalar, the
derivative of the cubic data restricted to the kernel of the full
endpoint Jacobi derivative is injective \textbf{if and only if} \[
                 U_0\cap(U_1+U_2)\ne\varnothing.                 \tag{L1}
\] The sum adds only the conserved flat labels \((p,k)\), with \(p\)
conjugate to \(v\) and \(k\) transverse. Every kinematically matched
open patch works. An arbitrarily small fixed patch suffices. Openness
alone fails if the bands miss each other. For example one may fix both
output bands to \(1<p<2,\ |k|<1\) and the input to \(2<p<4,\ |k|<2\) in
fixed units.

This determines the whole infinitesimal waveform from joint data. The
result concerns a derivative at zero, with no assertion of nonlinear
local inversion or stable continuation.

\subsection{Free data and the primitive that
survives}\label{free-data-and-the-primitive-that-survives}

Use \[
 ds^2=2\,du\,dv-dx^Tdx-\epsilon x^Th(u)x\,du^2,\qquad
 h\in C^\infty_c(K;\mathrm{Sym}_0(2,\mathbb R)).
\] Fix \(a<b\) enclosing both supports in their interior. We need
regular frames only on this finite interval. The Jacobi equation is
\(X''=\epsilon hX\). Write \(M_j=\int_a^b s^j h(s)\,ds\). For initial
position and velocity the derivative of the transfer matrix is \[
 \int_a^b
 \begin{pmatrix}
 (b-s)h(s)&(b-s)(s-a)h(s)\\
 h(s)&(s-a)h(s)
 \end{pmatrix}ds .
\] Indeed the forcing at \(s\) is \(h(s)[X(a)+(s-a)X'(a)]\) followed by
flat propagation. The lower row and then the upper right block show that
its kernel is exactly \(M_0=M_1=M_2=0\). Removing fixed flat propagation
factors preserves this kernel.

On it set \[
 P(u)=\tfrac12\int_a^u (u-s)^2 h(s)\,ds,\qquad
 P'''=h,\qquad B=P'.
\] Extend by zero outside \([a,b]\). The three moments kill the entire
polynomial to the right, so this is smooth. It may occupy gaps in \(K\).
Both \(B\) and \(P\) are symmetric and traceless. The condition on the second-order moment will align the \textbf{constants of
integration in the phases}.

\subsection{Physical external legs and
calibration}\label{physical-external-legs-and-calibration}

The baseline is \href{https://arxiv.org/pdf/1706.08925}{Adamo, Casali,
Mason and Nekovář, \emph{Scattering on plane waves and the double copy},
arXiv:1706.08925}, §§2.1, 3.1 and 4.1, especially (2.4)--(2.9),
(3.2)--(3.10) and (4.1)--(4.5). We use their positive \(v\)-frequency
sign, conjugate both outgoing waves, and insert the prescribed switch in
the vertex. We work before the mixed transverse Gaussian is evaluated.
Its inverse-matrix representation degenerates at flat space.

Let \(E_\pm\) solve the Jacobi equation with \(E=I,E'=0\) imposed at
\(c_-=a,c_+=b\) respectively. Columns are transverse Jacobi vectors.
Define \[
 D=E'E^{-1},\quad G=E^{-1}E^{-T},\quad
 F_\pm(u)=c_\pm I+\int_{c_\pm}^u G_\pm(s)\,ds.
\] Suppress a common branch index. The Wronskian makes \(D\) symmetric.
On the interval, \(E\) stays uniformly close to \(I\) for small
\(\epsilon\) by the integral equation. With \(z=(p,k)\) take \[
 \Phi_z=(\det E)^{-1/2}\exp i\left[
 pv-\tfrac p2 x^TDx+k^TE^{-1}x+\frac{k^TFk}{2p}\right].
 \tag{L2}
\] The sign follows also by substituting \(y=E^{-1}x,\ V=v-x^TDx/2\)
into the metric, using \(D'+D^2=\epsilon h\). The new metric is
\(2du\,dV-dy^TE^TE\,dy\). Its scalar equation gives \(F'=G\) and the
displayed determinant factor. Each mode matches precisely
\(e^{i(pv+k^Tx+u|k|^2/(2p))}\) on its own flat side.

Use \(d\mu(z)=dp\,d^2k/[(2\pi)^3\,2p]\). The null flux pairing of flat
modes gives \((2\pi)^3 2p\,\delta(z-z')\), so
\(\Psi_f^\pm=\int f(z)\Phi_z^\pm d\mu(z)\) has unit norm for
\(\|f\|_{L^2(d\mu)}=1\). Take arbitrary such \(f_j\in C_c^\infty(U_j)\).
With vertex convention \(-\lambda\chi\phi^3/3!\), the connected tree
amplitude is \[
 \frac{-i\lambda}{N_{12}}\int du\,dv\,d^2x\,\chi(u)
 \Psi^-_{f_0}\overline{\Psi^+_{f_1}}\overline{\Psi^+_{f_2}},
 \qquad N_{12}=\sqrt{1+|\langle f_1,f_2\rangle|^2}.
 \tag{L3}
\] The factor normalizes the two-boson creation product. It is known and
independent of the waveform. Multiplying it back and using homogeneity
gives the full packet trilinear form (antilinear in the outputs).

Differentiation here is legitimate. For a fixed packet the Fourier
transform in \((p,k)\) of its smooth weighted coefficient including the
\(F\)-phase is uniformly Schwartz in \((V,y)\), also after one parameter
derivative. Its support in labels is compact away from \(p=0\). The
coordinate change and inverse have uniformly bounded polynomial growth
with their needed derivatives. Pullback thus gives uniform rapid decay
in \((v,x)\) even after differentiation. Compact \(u\)-integration
completes the justification.

\subsection{The transverse delta in the mixed
derivative}\label{the-transverse-delta-in-the-mixed-derivative}

Write \(\delta\) for differentiation at zero when applied to a field. On
the free kernel, \[
 \delta E_\pm=B,\qquad \delta D_\pm=B',\qquad
 \delta G_\pm=-2B,\qquad \delta F_\pm=-2P,\qquad
 \delta(\det E_\pm)^{-1/2}=0 .
\] Indeed \(B''=h\) with zero data at both ends, and \(P(a)=P(b)=0\).
The last identity uses the vacuum trace. Hence the outgoing frames and
phases can be replaced by the incoming ones \textbf{through first order}
in (L3). This argument uses the actual mixed boundary conditions.

For the auxiliary common frame the \(v\)-integral gives
\(2\pi\delta(p_0-p_1-p_2)\), exact even for mixed frames. In the common
frame this cancels the quadratic \(x\)-phase. The transverse integral
gives \((2\pi)^2\det E\,\delta^{(2)}(k_0-k_1-k_2)\). Together the three
prefactors and Jacobian leave \((\det E)^{-1/2}\), with zero derivative.
Equivalently the shear variation multiplies the longitudinal mismatch
and the linear transverse variation only changes the delta Jacobian. No
derivative of a transverse delta survives. Generic mixed data at nonzero
curvature need not conserve transverse labels.

On the delta surface put \[
 p_0=p_1+p_2,\quad k_0=k_1+k_2,\quad
 r=k_1/p_1-k_2/p_2,\quad \mu_*=\frac{p_1p_2}{p_1+p_2}.
\] Expanding the square gives \[
 \frac{k_0k_0^T}{p_0}-\frac{k_1k_1^T}{p_1}-\frac{k_2k_2^T}{p_2}
 =-\mu_*rr^T .
\] Thus the common \(F\)-phase is \(-\mu_*r^TFr/2\), with flat value
\(-\omega u\) for \(\omega=\mu_*|r|^2/2\). In the convention
\(\widehat Q(w)=\int e^{-iwu}Q(u)\,du\), the full derivative is \[
 \boxed{\displaystyle
 \delta\mathcal A=
 \frac{-i\lambda(2\pi)^3}{N_{12}}
 \int \prod_{j=0}^2 d\mu(z_j)\,
 f_0\overline{f_1f_2}\,
 \delta(p_0-p_1-p_2)\delta^{(2)}(k_0-k_1-k_2)
 \ \underbrace{i\mu_* r^T\widehat{\chi P}(\omega)r}_{L(z_1,z_2)} .}
 \tag{L4}
\] Here each packet is evaluated at its own label. The measured quantity
involves the full vertex integral. The stripped scalar integrand alone
would discard the signal.

\subsection{Recovery from an open set of normalized
experiments}\label{recovery-from-an-open-set-of-normalized-experiments}

First, (L4) determines its continuous coefficient \(L\) everywhere on
the open set \[
 \mathcal O=\{(z_1,z_2)\in U_1\times U_2:\ z_1+z_2\in U_0\}.
\] To see this, take small output neighborhoods whose sums lie compactly
in \(U_0\), and a smooth input plateau equal to one on those sums before
normalization. After eliminating \(z_0\) the remaining weight is
strictly positive and smooth. If a difference of coefficients were
nonzero at a point, a constant phase would make its real part positive
throughout smaller neighborhoods. Nonnegative smooth nonzero output
bumps there give a nonzero difference after normalization. For exact
recovery the ratio of this localized integral to its known counterpart
with coefficient one tends to the coefficient as neighborhoods shrink,
with all known factors removed. No delta-normalized state is an
experiment.

Suppose (L1) holds. In a product neighborhood in \(\mathcal O\), fix
\(p_1,p_2,k_2\) and vary \(k_1\) in a disk, with \(k_0\) following the
sum. This describes the recovered coefficient, without requiring a
packet of zero width. The resulting open disk of \(r\)'s contains a
nonzero point, hence a polar rectangle \[
 r=\rho(\cos\theta,\sin\theta),\qquad
 0<\rho_-<\rho<\rho_+<\infty,\qquad \theta\in J
\] for an open arc \(J\). All choices can be made strictly inside the
original bands. For \(Q=\chi P\), write
\(\widehat Q_{11}=-\widehat Q_{22}=A\),
\(\widehat Q_{12}=\widehat Q_{21}=C\). Then \[
 \frac{L}{2i\omega}=A(\omega)\cos 2\theta+C(\omega)\sin 2\theta,
 \quad
 \omega\in I=(\mu_*\rho_-^2/2,\mu_*\rho_+^2/2).
\] Two angles in \(J\) with \(\sin(2(\theta_2-\theta_1))\ne0\) determine
both complex entries at \textbf{every} frequency in this same finite
interval. The phase mismatch and tensor weight are tied to the same
\(r\). The exactly collinear locus gives zero response and is
unnecessary.

Compact support makes each entry entire by differentiation under the
integral for complex frequency. Values on \(I\) uniquely determine the
entries, for example by the Taylor series at any interior point. Fourier
inversion recovers \(Q\). On the known positive neighborhood of \(K\),
\[
                         h=(Q/\chi)''' .
\] Set \(h=0\) elsewhere outside \(K\). No division across zeros of the
switch in gaps is needed. For arbitrary joint derivative data one can
first subtract the response of a known representative of the measured
moments. Choose a nonnegative smooth bump inside \(K\) positive on a
subinterval and multiply it by a quadratic matrix polynomial. The moment
system has the positive definite Gram matrix of \(1,u,u^2\) against the
bump. Compute that representative's derivative directly from (L2)--(L3)
and apply (L4) to the residual.

The switch preserves the longitudinal delta while allowing a nonzero
on-shell mismatch in the \(u\)-integral. It makes the full vertex finite
in time and weights the recovered primitive by a known function. On this
kernel \(P\) itself is already compact, so compact switching is not the
sole reason for analyticity. If the switch vanished on an open part of
the allowed interior, taking \(P\) supported there would hide \(P'''\).

\subsection{Failure cases and
precision}\label{failure-cases-and-precision}

If the matching condition (L1) fails, (L4) vanishes on every allowed
triple. Let \(g\) be any nonzero real smooth bump compactly supported
inside \(K\), and \(T=\mathrm{diag}(1,-1)\). Then \(h=g'''T\) is nonzero
and all three moments vanish by integration by parts. Its linearized
tidal curvature is nonzero wherever \(g'''\ne0\), since the transverse
Hessian of the metric perturbation is \(-2h\) in the \(uu\) component.
An infinitesimal diffeomorphism of flat space has zero linearized
curvature. Small scaling keeps the finite observation interval regular.
This example also covers a zero vertex coupling.

For a precision check take \(P_n=n^{-3}g(u)\cos(nu)T\) and
\(h_n=P_n'''\). The moments vanish exactly, while
\(\|h_n\|_2\to\|gT\|_2/\sqrt2\) by expanding the derivative and
averaging the leading sine squared. On every fixed bounded mismatch
interval \(\widehat{\chi P_n}\) decays faster than every inverse power
of \(n\) by Fourier translation of the smooth compact product. So does
\(L\), since \(\mu_*|r|^2=2\omega\). For bounded bands separated from
\(p=0\) this holds uniformly for the normalized packet responses too.
Indeed the mass-shell weights are bounded there, and the remaining
absolute integral is controlled by \(\|f_0\|_2\|f_1\|_1\|f_2\|_2\) in
Lebesgue norms by convolution, uniformly bounded by finite volume and
normalization. If a band approaches zero longitudinal momentum, bounded
labels alone need not bound the mismatch. The uniqueness proof uses only
an interior finite patch.

Thus even on matched bands with a positive longitudinal lower cutoff
there is no continuous inverse into tidal \(L^2\) for unrestricted
profiles with the supremum packet error norm. Exact separation of every
nonzero free-invisible direction follows from the full family of complex
measurements. A single fixed complex reading supplies at most two real
linear constraints on that infinite-dimensional kernel.

\section{Flat linearization with a fixed Brinkmann
aperture}\label{flat-linearization-with-a-fixed-brinkmann-aperture}

Keep the flat differential, endpoint kernel, external calibration and
\(u\)-switch, but multiply the vertex by a known spatial profile
\(\eta(v)\xi(x)\). The aperture is fixed in Brinkmann coordinates,
independently of the tidal perturbation and packets. This is a different
measurement from the homogeneous interaction of the preceding section:
there are no momentum deltas, and the matching condition (L1) is no
longer required.

On the flat first-order Jacobi kernel, the full
complex tree response is injective for \textbf{every} triple of nonempty
bounded open bands in \((0,\infty)\times\mathbb R^2\). There is no
overlap condition. Any one fixed pair of real, nonnegative, nonzero
smooth compact apertures \(\eta(v),\xi(x)\) works. The proof below even
uses nonzero longitudinal and transverse mismatches at the extraction
step.

An explicit prescription is to fix any \(V,R>0\) before taking data and
set \[
 b(t)=
 \begin{cases}\exp[-1/(1-t)]&t<1,\\0&t\ge1,\end{cases}
 \qquad
 \eta(v)=b(v^2/V^2),\qquad \xi(x)=b(|x|^2/R^2).
\] Neither radius is varied. All windows are fixed in the calibrated
Brinkmann coordinates.

\subsection{Differentiate the aperture
experiment}\label{differentiate-the-aperture-experiment}

Use the same overall-sign convention as for the flat leg above,
\(ds^2=2du\,dv-dx^Tdx-\epsilon x^Th(u)x\,du^2\) with real smooth
symmetric trace-free \(h\) supported in the allowed compact set \(K\).
The volume density is one. The vertex is
\(-\lambda\chi(u)\eta(v)\xi(x)\phi^3/3!\), with known \(\lambda\ne0\)
and smooth compact \(\chi>0\) on a neighborhood of \(K\). For a
difference of profiles in the stipulated free kernel use the identities
already established for the endpoint kernel \[
 \int s^j h(s)\,ds=0\quad (j=0,1,2),\qquad
 P(u)=\tfrac12\int_{-\infty}^u(u-s)^2h(s)\,ds,\qquad P'''=h .
\] The moments make \(P,P',P''\) vanish on both exterior sides.

For clarity, in the positive-\(p\) convention of
\href{https://arxiv.org/pdf/1706.08925}{Adamo, Casali, Mason and
Nekovář, §§3.1 and 4.1}, the massless scalar leg with label \(z=(p,k)\)
has flat phase \(\varphi_z=pv+k^Tx+u|k|^2/(2p)\). The calibrated in and
out phases both have variation \[
 \delta\varphi_z=-\tfrac p2 x^TP''x-k^TP'x-\tfrac1p k^TPk . \tag{A1}
\] Indeed, for the Jacobi frame \(E\) normalized to the identity with
zero slope on its own side, the variations of \(E'E^{-1},E^{-1},F\) are
respectively \(P'',-P',-2P\), where \(F'=E^{-1}E^{-T}\) and \(F=uI\) on
that side. These enter the phase as
\(-p x^TE'E^{-1}x/2+k^TE^{-1}x+k^TFk/(2p)\) in addition to \(pv\). The
amplitude factor \((\det E)^{-1/2}\) has zero variation by
tracelessness. Only the fixed finite interval containing the switch and
wave is needed, where the frames remain regular near zero.

Write \(s_0=1,\ s_1=s_2=-1\) for one incoming and two conjugated
outgoing legs. Define \[
 d=\sum_j s_jp_j,\quad l=\sum_j s_j k_j,\quad
 S=\sum_j s_j\frac{k_j k_j^T}{p_j},\quad t=\tfrac12\operatorname{tr}S .
\] The signed flat phase is \(d\,v+l^Tx+tu\). Define the finite moments
\[
\begin{gathered}
 Y(d)=\int\eta(v)e^{i d\,v}\,dv,\qquad
 X_j(l)=\int \xi(x)e^{il^Tx}x^{\otimes j}\,d^2x\quad(j=0,1,2),\\
 Q_j(t)=\int \chi(u)P^{(j)}(u)e^{itu}\,du .
\end{gathered}
\] Use \(A:B=\sum_{ab}A_{ab}B_{ab}\) without conjugation. The derivative
kernel of the integrated product of the three legs, before the vertex
factor, is exactly \[
 \boxed{\displaystyle
 L=-iY(d)\left[
 \tfrac d2 X_2(l):Q_2(t)
 +l^T Q_1(t)X_1(l)
 + X_0(l)\, S:Q_0(t)\right].} \tag{A2}
\] In fact (A1) gives the signed polynomial \(-d\,x^TP''x/2-l^TP'x-S:P\)
at fixed integration coordinates. Multiplication by \(i\) and
integration give (A2). This retains both the chirp and the displacement
of the transverse interference pattern relative to the aperture. There
is no change to a moving window, no momentum delta and no replacement of
\(Q_j\) by powers of frequency times \(Q_0\). Such a replacement would
generally miss derivatives of the switch.

\subsection{What the packet data
determine}\label{what-the-packet-data-determine}

For each band \(U_j\) take any \(f_j\in C_c^\infty(U_j)\) of unit norm
in \(d\mu=dp\,d^2k/[(2\pi)^3 2p]\). Superposing the corresponding legs
gives the physical null-flux normalized packets. For the normalized
bosonic output the measured derivative is \[
 \delta\mathcal A=
 \frac{-i\lambda}{\sqrt{1+|\langle f_1,f_2\rangle|^2}}
 \int f_0(z_0)\overline{f_1(z_1)f_2(z_2)}\,
 L(z_0,z_1,z_2)\prod_j d\mu(z_j).
\] Compact spacetime support and compact individual packet supports away
from \(p=0\) justify differentiation and interchange of integrals. No
uniform lower band edge is needed.

Suppose two profiles give equal data. For their difference, if \(L\)
were nonzero at a point of the product of the bands, a constant phase
would give strictly positive real part on a product neighborhood.
Unit-normalized nonnegative smooth bumps there, with the phase put on
the input, would contradict equality. Thus \(L\) vanishes throughout
that open product. Equivalently one can recover local kernel values by
shrinking bumps and dividing the trilinear integral by the known product
of their integrals. Every bump used has finite norm.

The moments in (A2) are entire in their arguments by compact support.
The map from the nine real label components to \(d,l,S,t\) is rational
with denominators only the \(p_j\), hence locally holomorphic upon
complexification around every positive-label point. In particular the
conjugated legs have already supplied their minus signs on real labels.
The extension uses ordinary bilinear products, with no complex
conjugation of the continued labels. Thus \(L\) is jointly real analytic
on the connected domain \[
 \mathcal D=\big((0,\infty)\times\mathbb R^2\big)^3 .
\] The real analytic identity theorem gives \(L=0\) on all of
\(\mathcal D\). Only the integrated kernel is continued. The arbitrary
smooth packet functions need no analyticity. Evaluations below are
consequences of this identity and require no additional preparations.

\subsection{Angular subtraction at fixed nonzero
mismatches}\label{angular-subtraction-at-fixed-nonzero-mismatches}

Choose \(d>0\) and \(l\ne0\) small enough that \(Y(d)X_0(l)\ne0\). Both
factors are strictly positive at zero and continuous. For the displayed
apertures \(dV<\pi/2,\ |l|R<\pi/2\) suffice by taking real parts. This
choice involves only known windows.

Fix \(p>0\) and use the following label family in the identity on
\(\mathcal D\), with \(n\) a unit transverse vector and \(q>0\): \[
 p_0=2p+d,\quad p_1=p_2=p,\qquad
 k_0=l,\quad k_1=qn,\quad k_2=-qn .
\] Direct substitution gives precisely the chosen mismatches and \[
 S(n)=\frac{ll^T}{2p+d}-\frac{2q^2}{p}nn^T,\qquad
 t=\frac{|l|^2}{2(2p+d)}-\frac{q^2}{p}.
\] The frequency is independent of direction. At the same \(q\),
subtract the kernel for the perpendicular direction \(n^\perp\). Both
aperture correction terms in (A2) cancel, as does the common \(ll^T\)
term. Since \(Q_0\) is trace-free, \[
 L(n)-L(n^\perp)
 =\frac{4i q^2}{p}Y(d)X_0(l)\, n^T Q_0(t)n . \tag{A3}
\] The two directions in each subtraction are orthogonal, so the
subtraction is distinct from exchanging identical output particles,
which sends \(n\) to \(-n\).

Take \(n=e_1\) and \(n=(e_1+e_2)/\sqrt2\) in (A3). These contractions
yield \((Q_0)_{11}\) and \((Q_0)_{12}\), respectively. Both vanish. Any
fixed \(0<q_-<q<q_+<\infty\) sweeps a nonempty open interval of \(t\)
because \(dt/dq=-2q/p\). No independent temporal frequency has been
prescribed.

Each entry of \(Q_0\) is entire, so vanishing on that interval gives
\(Q_0\equiv0\). Fourier uniqueness gives \(\chi P=0\). On the positive
neighborhood of \(K\), \(P=0\) and therefore \(h=P'''=0\). Outside \(K\)
the tidal difference already vanishes. This proves injectivity,
including when \(K\) has gaps.

\textbf{Scope.} One fixed finite aperture suffices. Its compact support
makes the label kernel analytic across mismatched bands, and its nonzero
mean supplies a usable neighborhood for (A3). The argument uses exact
complex data for the whole allowed packet family and concerns only the
flat derivative on the free kernel.

\section{Finite-aperture inversion with packet noise}
\label{packet-noise}

Fix the preceding aperture, three open bounded label bands, and an
interval contained in the interior of the allowed compact time support
\(K\). Let \(s>0\). In this section the three free moments are known
exactly. Impose \(\|h\|_{H^s}\le M\) on the real trace-free tidal
perturbation. Write \(\|\mathcal D h\|_{\rm pkt}\) for the supremum of
the absolute flat differential amplitude over all allowed triples of
unit-norm packets, with fixed nonzero coupling. On unrestricted bands
it can be taken as an extended seminorm; compact interior data suffice
for the general upper bound. In the deterministic noise model each
complex packet readout has additive error, with supremum bounded by
\(\varepsilon\). Define
\[
 \omega_s(\varepsilon;M)=\sup\{\|h\|_2:
       \operatorname{supp}h\subset K,\ h\text{ has zero free moments},\
       \|h\|_{H^s}\le M,\ \|\mathcal D h\|_{\rm pkt}\le\varepsilon\}.
\]
For smooth profiles, and also for their supported \(H^s\) extension,
if all three bands have bounded affine frequencies \(|k_j|^2/p_j\),
then, as \(\varepsilon/M\downarrow0\),
\[
 \omega_s(\varepsilon;M)\asymp
 M\left(\frac{\log\log(M/\varepsilon)}
              {\log(M/\varepsilon)}\right)^{s}.
 \tag{N1}
\]
Constants may depend on the fixed apertures, bands, support and \(s\),
not on \(\varepsilon/M\). The upper bound holds on any of the
preceding open bounded bands. The deterministic minimax risk on this zero-moment class lies between
\(\omega_s(\varepsilon;M)\) and \(\omega_s(2\varepsilon;2M)\).
For the lower bound, zero data are consistent with each pair of
opposite perturbations. For the upper bound, select any feasible
profile; its difference from the truth lies in the ball of radius
\(2M\) with data norm at most \(2\varepsilon\).
When exact nonzero free data are prescribed, the upper argument
applies to differences; a lower construction there requires a
corresponding symmetric perturbation class with Sobolev slack.

\paragraph*{A supported factorially hidden sequence.}
Fix \(J\Subset\operatorname{int}K\), a center \(u_0\), a unit real
trace-free symmetric matrix \(T\), and \(3N+1\) real smooth disjoint
translated bumps in \(J\), each of width \(\ell\asymp N^{-1}\) and
\(L^2\) norm one. Take a real combination \(P_N\) with coefficient
vector of Euclidean norm one satisfying the \(3N\) homogeneous constraints
\[
 \int (u-u_0)^m\chi(u)P_N^{(j)}(u)\,du=0,
 \qquad m<N,\quad j=0,1,2 .
\]
Set \(h_N=P_N'''T\) after scaling \(P_N\) by \(c_sM\ell^{s+3}\).
The first three moments vanish by compactly supported integration by
parts, and its causal triple primitive is exactly \(P_NT\).
Disjoint support gives exact \(L^2\) derivative scaling before the
rescaling; interpolation of the integer derivative bounds gives
\(\|h_N\|_{H^s}\le M\), and \(\|h_N\|_2\gtrsim M N^{-s}\).
On the physical affine mismatch range \(|t|\le\Omega\),
the real Taylor remainder of \(e^{it(u-u_0)}\) bounds each temporal
factor of (A2) by \(CM\ell^{s+3-j} C_0^N/N!\).
Under the affine cap all coefficients in (A2) stay bounded, including
when a band approaches \(p=0\). Such a band has finite mass in
\(d\mu\), since at each \(p\) the cap confines the transverse area to
\(O(p)\). Cauchy--Schwarz in each packet, and the exact bosonic
normalization between \(1\) and \(\sqrt2\), give
\(\|\mathcal D h_N\|_{\rm pkt}\le CM C_0^N/N!\).
Choose \(N\) a sufficiently large constant times
\(\log(M/\varepsilon)/\log\log(M/\varepsilon)\).
The same construction with \(s=0\) excludes a uniformly vanishing
modulus for that ball.

\paragraph*{From measured packets to a Fourier interval.}
For the upper bound use only interior compact label boxes in the
given open bands, with \(p_j\) bounded away from zero. Nonnegative unit
shell-\(L^2\) smooth bumps of radius \(r\) in the three coordinates of
each leg have shell integrals \(\asymp r^{3/2}\). The kernel and its
first label derivatives are bounded by \(CM\) in these boxes by the
explicit (A2) and fixed supports. Dividing the packet average by its
three known integrals, with the correct overlap factor, yields
\[
 |L|\le C(\varepsilon r^{-9/2}+Mr)
 \le CM(\varepsilon/M)^{2/11}
\]
on smaller fixed boxes. Continue the integrated kernel, not the
packets, to the compact real family used in (A3), with \(p,q\)
in fixed positive compact ranges. A common complex tube of fixed
width about the convex hull with the small box exists: each real
\(p_j\) has a fixed positive minimum there and the compact-support
integrals in (A2) are uniformly bounded by \(CM\) on a sufficiently
small tube. For completeness, along each real segment use a fixed
chain of complex disks. Interpolate at \(n\) equally spaced real
nodes on an input interval of radius \(r_0\) where the function is
bounded by \(m\). The interpolation polynomial on radius \(2r_0\)
is bounded by \(m C^n\) (bound the cardinal denominators using
factorials); the contour remainder on radius \(16r_0\) is bounded
by \(CM5^{-n}\), from the ratio of the node products. Balancing the
two bounds gives a fixed positive Hölder exponent on the next
interval. The tube has uniform width and the compact family has a
bounded path length, so a finite uniform number of disks suffices.
Equation (A3), with its nonzero prefactor bounded away from zero on
the chosen angular family, then gives
\[
 \sup_{t\in I}|\widehat{\chi P}(t)|
       \le CM(\varepsilon/M)^\beta
\]
for a fixed open frequency interval \(I\) and some \(\beta>0\)
(shrink \(I\) to a closed interval with nonempty interior for interpolation).

\paragraph*{Continuing the extracted time transform.}
Put \(Q=\chi P\). The primitive \(P\) is supported in the
convex hull of \(K\), not necessarily in \(K\) if it has gaps.
The fixed compact time domain and the three zero moments give
\(\|Q\|_{H^{s+3}}\le CM\).
For each Fourier entry \(F=\widehat Q\), the same support gives
\(\sup_{t\in\mathbb R}|F^{(j)}(t)|\le CM R^j\), with a fixed \(R\).
Interpolate from \(n\) equally spaced real nodes on \(I\) to
\(|t|\le\Lambda\). The cardinal denominator factorials give a bound
\(CM(\varepsilon/M)^\beta(C\Lambda)^n\) for the polynomial, while
the real divided-difference integral gives \(CM(C\Lambda)^n/n!\)
for its remainder, equally for complex entries by the integral
representation. Take \(n\) a sufficiently large constant times
\(\Lambda\), then \(\Lambda\) a sufficiently small constant times
\(\log(M/\varepsilon)/\log\log(M/\varepsilon)\). Both estimates
on \([-\Lambda,\Lambda]\) are exponentially small in \(\Lambda\).
The remaining \(H^3\) tail is \(O(M\Lambda^{-s})\), by the
\(H^{s+3}\) bound. A fixed smooth cutoff equal to one near \(K\)
where \(\chi>0\) bounds \(h=P'''\) in \(L^2\) by \(C\|Q\|_{H^3}\).
This proves (N1). If \(K\) has gaps, the cutoff is applied on a
neighborhood of the full support of \(h\), not where \(\chi\) can
vanish; the derivatives of the cutoff vanish there.

\paragraph*{Unbounded affine frequencies can change the noise law.}
As a contrasting sufficient condition, let both daughter bands
contain a fixed full transverse annulus for every \(0<p<p_*\),
and the incoming band a neighborhood of \((d,l)\) with \(d>0\),
\(l\ne0\) and \(Y(d)X_0(l)\ne0\).
The angular extraction (A3) is directly in the physical bands for
arbitrarily negative \(t\): hold a transverse radius inside the
annulus and take \(p_1=p_2=p\asymp |t|^{-1}\), \(p_0=2p+d\).
The two small-\(p\) bumps each have shell-\(L^1\) mass
\(\asymp r^{3/2}p^{-1/2}\) for \(r\ll p\). Derivatives of the explicit
kernel in these boxes are \(O(Mp^{-3})\): temporal derivatives of
the compact-support Fourier factors are uniformly bounded, their
label gradients cost \(O(p^{-2})\), and the largest kernel coefficient
costs \(O(p^{-1})\). Divide the packet extraction error by the angular
factor of order \(p^{-1}\), obtaining
\[
 |\widehat Q(t)|\le C(\varepsilon p^2r^{-9/2}+Mp^{-2}r)
      \le CM(\varepsilon/M)^{2/11}(1+|t|)^{14/11}
\]
by \(r=(\varepsilon/M)^{2/11}p^{8/11}\) when \(r\ll p\).
Reality gives the opposite-frequency estimate. The finite interval
between these two bounds is covered by the same fixed-tube argument
and fixed real interpolation, with a possibly smaller exponent
\(\beta>0\). Integrating in \(H^3\) to \(\Lambda\) costs the factor
\(\Lambda^{3+14/11+1/2}\) in the high-frequency part, and the tail
is \(CM\Lambda^{-s}\). The large-frequency estimate is used only up to the balanced cutoff
\(\Lambda\asymp (M/\varepsilon)^{4/(22s+105)}\). Since
\(r/p=(\varepsilon/M)^{2/11}p^{-3/11}\) and
\(p\gtrsim \Lambda^{-1}\) on this range, \(r/p\) tends uniformly to zero.
It gives an upper modulus \(CM(\varepsilon/M)^\gamma\) with
\(\gamma=\min\{\beta,4s/(22s+105)\}>0\).
This is not claimed sharp in the soft-longitudinal geometry. It shows
why bounded label bands alone do not imply the two-sided law (N1).

\section{Primary-source comparison and
limits}\label{primary-source-comparison-and-limits}

\begin{itemize}
\tightlist
\item
  \href{https://arxiv.org/html/2407.00174v2}{Harte, Mieling, Oancea and
  Steininger, arXiv:2407.00174v2}, Sections II.2--II.4 and
  (3.9)--(3.10). Their two fundamental solutions A and B give our E and
  B with initial time zero. Their flat intercept transfer has blocks
  \(E-E', B-B',E',B'\) at unit exit. Matching the weak moments alone
  would discard higher orders. Their free-field and memory results
  supply the comparison problem.
\item
  \href{https://arxiv.org/pdf/1706.08925}{Adamo, Casali, Mason and
  Nekovar, arXiv:1706.08925}, Section 3.1 and (4.1)--(4.5). The scalar
  mode determinant and integrated inverse transverse metric give W and
  Q. Their common incoming basis integral (4.3) already contains the
  determinant weight and phase used here, with frequency signs, switch
  and state normalization as specified above. Their mixed basis
  (4.4)--(4.5) retains a transverse Gaussian. Section 4 here explains
  why the common free map permits a different basis of physical outgoing
  packets for this comparison.
\end{itemize}

The argument in Sections 2--5 combines an exact equal-transfer
construction with a recovery map from the two phase marginals.
For the underlying inverse Fourier problem the characteristic
logarithmic-over-logarithmic loss already appears, for instance, in
\href{https://arxiv.org/abs/1605.03866}{Lederman--Steinerberger,
arXiv:1605.03866}; see also
\href{https://arxiv.org/abs/2005.01414}{Isaev--Novikov, arXiv:2005.01414}
for compact-support Fourier synthesis. The additional work here is the
physical packet-to-Fourier reduction, a matching lower construction
with the true kernel's three temporal forms and free moments, and
the different conditional soft-longitudinal regime.
The general vertex formula and the free memory reduction are the
starting points for the inverse problem studied here.

\section{Scope}\label{scope}

The exact nonlinear conclusion for the weak diagonal family neither supplies a single universal separating packet
triple nor bounds the probability or an inverse under noisy data.
Throughout, the endpoints use the same reference frames and clock; the
coupling is a theoretical scalar probe, not the measurement of a
self-interacting gravitational signal. Both finite-band theorems are strictly flat-linearized; the finite-aperture noise theorem requires the stated support and Sobolev prior, exact free moments, and noise in the complex packet amplitude. It does not address curved-base derivatives or probability-only identification.

\section*{Declarations}

\textbf{Funding.} This research received no external funding.

\textbf{Conflicts of interest.} The author declares no conflicts of interest.

\textbf{Data availability.} All results are analytic. No datasets or external
computational inputs were used.

\textbf{AI disclosure.} The author directed the research through conversations with an AI assistant. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author checked and understood some, but not all, parts of the work.

\end{document}